\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}\newcommand{\Sph}{\mathbb S}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dd}{\,\mathrm d}

\title{Endpoint radii and dense extremality for bodies of constant width}
\author{Jiaren Lyu\\\small Communicating contributor; AI-generated proof candidate}
\date{2 January 2027}
\hypersetup{pdftitle={Endpoint radii and dense extremality for bodies of constant width},pdfauthor={Jiaren Lyu (communicating contributor)}}
\begin{document}
\maketitle
\begin{abstract}
A body has constant width if every pair of parallel supporting planes is separated by the same distance. Can every such body be approximated by one that cannot be split as a nontrivial average of other constant-width bodies? We present a proof candidate for an affirmative answer to Schneider's density question in all dimensions. More precisely, among centered bodies of width one, a dense countable intersection of open sets consists of bodies whose principal tangential radii are all zero or one at almost every normal direction. In dimensions at least four this rules out intermediate radii left open by the earlier typical-curvature theorem. The statement concerns normal directions, not almost every boundary point; it does not characterize every extreme body.
\end{abstract}

\section{Statement and previous work}
Fix $n\ge2$, let $m=n-1$, and endow the unit sphere $\Sph^m$ with the round metric $g$ and its surface measure $\sigma$. Let $X$ be the convex set of support functions $h$ of Euclidean convex bodies of width one with Steiner point zero; distance is the uniform norm, equivalently Hausdorff distance. Write
\[
       A_h=g^{-1}(\nabla^2h+hg).
\]
At almost every normal this self-adjoint map gives the principal tangential radii as its eigenvalues. Unless otherwise specified, almost everywhere refers to $\sigma$.
\begin{theorem}\label{main}
The set of $h\in X$ such that $A_h(u)$ is an orthogonal projection at almost every $u$ is a dense $G_\delta$ in $X$. Each such $h$ is extreme in $X$.
\end{theorem}
\begin{corollary}\label{dense}
Relatively indecomposable bodies are dense among the bodies of constant width, in every dimension.
\end{corollary}
Here relative indecomposability means that in a Minkowski decomposition into bodies of constant width all positive-width summands are homothetic to the original body. Indeed if $K=L+M$ has width one, the summand widths $s,t$ add to one. A width-zero summand is a point. Otherwise, recentering and dividing the summands by $s,t$ yields a convex combination with coefficients $s,t$ in $X$. Conversely every decomposition in $X$ gives such a sum. Scaling and translating recovers the case of arbitrary positive width.

Schneider asked for density separately from a characterization of all relatively indecomposable bodies \cite[\S3.2, Note 11, pp.~156--157, especially p.~157]{S93}; see also \cite[\S3.2, Note 16, p.~171]{S14}. Theorem~\ref{main} supplies a sufficient condition, not a converse. Once density of extremes is known, their being residual is automatic here: the nonextreme points of a compact metrizable convex set are the union over $j\ge1$ of compact sets of midpoints of pairs at distance at least $1/j$. Any point strictly between distinct endpoints is the midpoint of a shorter nondegenerate segment. What adds geometric content to density is the assertion about \emph{all} the radii.

B\'ar\'any and Schneider \cite[Theorems 1.1 and 1.2]{BS} distinguish normal measure from boundary area. Their normal-direction conclusion for a typical body says that at almost every normal all radii are one or at least one is zero. At antipodes the radii complement each other. Thus except for the two pure spectra, both zero and one must occur. For $m=1,2$ this already gives the full endpoint spectrum. For $m=3$, for example, the list $(0,\tfrac12,1)$ is compatible with both old alternatives: this observation concerns the algebra of the alternatives, not a constructed body. The improvement begins at $n=4$. Kallay \cite{Ka} treats planar extreme bodies of prescribed width. Hynd \cite{Hy1,Hy2} gives another route to three-dimensional density via Meissner polyhedra. The perturbations below use familiar ideas from Hessian differential inclusions; for a Euclidean orthogonal-Hessian problem see Dacorogna--Marcellini--Paolini \cite{DMP}. We claim no new general method of convex integration.

\section{Admissibility and an upper semicontinuous defect}
For a support function $h$ let $H(x)=|x|h(x/|x|)$, with $H(0)=0$. Width one means $H(x)+H(-x)=|x|$. Both terms on the left are convex, so as matrix measures away from the origin, $0\le D^2H\le D^2|x|$. On compact annuli this bounds the density of $D^2H$ and excludes a singular part. Hence $H\in C^{1,1}_{\mathrm{loc}}$ off the origin and $0\le A_h\le I$ almost everywhere: homogeneity gives radial kernel and tangential Hessian $|x|^{-1}A_h$. Identifying tangent spaces by the antipodal isometry gives $A_h(-u)=I-A_h(u)$.

Conversely, suppose $h\in C^{1,1}$, $h(u)+h(-u)=1$, and $0\le A_h\le I$. Its homogeneous extension has positive semidefinite distributional Hessian away from zero and so is locally convex there (mollify on small balls). On every line missing zero it is convex; on a line through zero the consecutive slopes are $-h(-u)$ and $h(u)$, in the correct order by width. Thus $H$ is convex and is a support function. Positive width in every direction implies full dimension.

The Steiner point $s(h)=n\int uh(u)\dd\sigma/\sigma(\Sph^m)$ lies in the body, is continuous and Minkowski-linear. Subtracting $s(h)\cdot u$ centers $h$ without changing $A_h$. A body of width one has diameter one; centered ones form a bounded family. The selection theorem and closedness of the defining conditions give compactness, in particular completeness, of $X$ \cite{S14}.

Define
\[
 E(h)=\int_{\Sph^m}\big(\tr A_h-\tr A_h^2\big)\dd\sigma.
\]
Each eigenvalue contributes $\lambda(1-\lambda)\ge0$, so the zero set has the property in Theorem~\ref{main}. Integration by parts and the antipodal identity give $\int\tr A_h=m\int h=m\sigma(\Sph^m)/2$. If $h_j\to h$ uniformly, $A_{h_j}\to A_h$ in distributions; the uniform pointwise bound and density of smooth tensor fields upgrade this to weak $L^2$ convergence. Weak lower semicontinuity of the squared $L^2$ norm makes $E$ upper semicontinuous. Thus $\{E<t\}$ is open for $t>0$.

\section{Denseness of the strict sublevels}
Smooth $h$ with $\delta I\le A_h\le(1-\delta)I$ for some $\delta>0$ are dense in $X$. Convolve the rotation orbit with a smooth approximate identity on $SO(n)$; this is a convex average of rotated supports and retains width and centering. Then take a small positive convex combination with the centered radius-$1/2$ ball. Both approximations converge uniformly.

Fix such an $h$, a neighborhood in $X$, and $t>0$. Put $S=\sigma(\Sph^m)$. Choose $0<\tau<\min(\delta/2,1/8)$ with $2m\tau S<t/2$ and choose $\epsilon>0$ with $m\epsilon/4<t/2$. Around each point of an open hemisphere, take geodesic normal coordinates $y$, using an orthonormal eigenbasis of $A_h$ at the center. There the metric matrix is $I$ and the covariant matrix $B=\nabla^2h+hg$ equals $D=\operatorname{diag}(\lambda_1,\ldots,\lambda_m)$. Shrink the permitted radii so that, on the whole ball, $\|g-I\|,\|B-D\|\le e:=\tau/100$ (operator norm). These sufficiently small balls with closures in the hemisphere form a fine Vitali covering. Take finitely many disjoint balls from a disjoint covering up to a null set, so that together with their antipodes they omit area less than $\epsilon/2$. The equator is null. On each ball choose a slightly smaller concentric core, leaving total omitted area, including collars, less than $\epsilon$ across both hemispheres. Choose a smooth compactly supported cutoff $0\le\chi\le1$ equal to one on the core.

For each eigenvalue choose a $1$-periodic $C^{1,1}$ function $q_i$ whose second derivative has two constant levels: $1-\tau-\lambda_i$ on a fraction $(\lambda_i-\tau)/(1-2\tau)$ of the period, and $\tau-\lambda_i$ on the rest. The levels have mean zero. Integrate once, adjust the integration constant to make the primitive have zero mean, and integrate once more; this gives bounded periodic $q_i,q_i'$. On the ball put
\[
 f_k(y)=k^{-2}\chi(y)\sum_{i=1}^m q_i(ky_i)
\]
and extend by zero. Then $f_k=O(k^{-2})$ in $C^0$, $df_k=O(k^{-1})$, and almost everywhere
\[
 \nabla^2 f_k+f_kg=\chi\operatorname{diag}\big(q_i''(ky_i)\big)+R_k,
 \qquad \|R_k\|=O(k^{-1}).
\]
Indeed terms containing a first derivative of $q_i$ gain one factor $k^{-1}$, and the connection acts only on $df_k$; cutoff derivatives are fixed on the finite family. Take a common $k$ with $\|R_k\|\le e$.

The model matrix $M=D+\chi\operatorname{diag}(q_i'')$ has eigenvalues in $[\tau,1-\tau]$. The perturbed covariant matrix $B'$ differs from $M$ by at most $2e$, so $0<B'<g$. For every Euclidean unit vector $v$,
\[
 \left|\frac{v^\top B'v}{v^\top gv}-v^\top Mv\right|
     \le\frac{2e+e}{1-e}<\tau/2.
\]
On each core every eigenvalue of $M$ is either $\tau$ or $1-\tau$. The min--max principle bounds the difference of corresponding ordered eigenvalues of $(B',g)$ and $M$ by $\tau/2$. Thus every true radius there is within $2\tau$ of an endpoint and the defect density is at most $2m\tau$.

Sum the bumps in the selected hemisphere and extend oddly to the opposite one. The global $C^{1,1}$ perturbation vanishes near the equator. Antipodal complementation preserves both admissibility and defect; off the patches nothing has changed. Recenter the resulting support by its Steiner point, which contributes $O(\|f_k\|_\infty)$ in uniform norm and no curvature tensor. Taking $k$ large enough puts the new support in the original neighborhood. On the remaining area the defect is at most $m/4$, so its total is bounded by $2m\tau S+m\epsilon/4<t$. This proves density.

\section{Endpoint tensors imply extremality}
By the Baire theorem, $\bigcap_{j\ge1}\{E<1/j\}=\{E=0\}$ is a dense $G_\delta$. Take $h$ in this set, and suppose $h=(1-s)h_0+sh_1$ with $0<s<1$ and $h_i\in X$. At almost every normal, $P=A_h$ is a projection and $P=(1-s)A_{h_0}+sA_{h_1}$ with $0\le A_{h_i}\le I$. On $\ker P$ both positive semidefinite forms vanish, so each operator vanishes there. Applying the same observation to $I-P$ shows that both are the identity on $\operatorname{im}P$. Hence $A_{h_0}=A_{h_1}$ almost everywhere. The difference $v=h_0-h_1$ obeys $\nabla^2v+vg=0$ in distributions. Taking the trace, $(\Delta+m)v=0$; on $\Sph^m$ this eigenspace consists of the restrictions of linear functions, including for $m=1$. Centering removes the linear term, giving $h_0=h_1$ as required. \hfill$\square$

\paragraph{Provenance.} The mathematical argument and manuscript were generated primarily by OpenAI's ChatGPT Astra agents at Jiaren Lyu's request, followed by AI-assisted checks and citation review. Jiaren Lyu is the communicating contributor and does not claim personal derivation of the proof. No independent human proof verification or proof-assistant certification is claimed.

\end{document}